\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.22in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,65,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Local unitary cancellation for three parties and failure for four},
 pdfauthor={},pdfsubject={Tensor products, orbit closures and finite abelian stabilizer states}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\pr}{\boxtimes}
\newcommand{\lu}{\mathrel{\sim_{\mathrm{LU}}}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\pa}{\mathcal P}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Local unitary cancellation for three parties\\[4pt]and failure for four\par}
\end{center}
\begin{abstract}
Suppose two pure states become locally unitarily equivalent after the
same auxiliary state is appended to both. Each party can mix all of
its registers. We prove that the auxiliary state can always be
cancelled for three parties. The proof deforms a completely positive
map until all permutation contractions of a fixed degree are nonzero.
It also gives cancellation for products of overlapping three-party
auxiliaries on any number of parties. For three-party degenerations
with semistable target we recover the closed orbits, even for an
unstable auxiliary.

For four parties we give a counterexample using a finite abelian
phase space of exponent $32$. The two states have flat two-party
marginals and remain inequivalent at every common positive power.
One returned copy of a fixed state gives equivalence at all those
powers. Using Diao's uniform filtering theorem we obtain exact copy
thresholds even at squared fidelity strictly above $99/100$.
\end{abstract}

\section{The cancellation question}\label{sec:intro}

A shared state can have several registers at one laboratory. After a
second state is added there is no physical reason to insist that a
unitary at that laboratory respect the distinction between old and
new registers. Suppose a product of such unitaries implements
\[
          A\pr C \longmapsto B\pr C.
\]
The last register at each site belongs to the returned state $C$,
which is uncorrelated with the new state $B$. Can one obtain $B$
from $A$ with local unitaries alone?

For two parties the answer follows from the Schmidt decomposition.
Take any positive integral moment of the squared Schmidt coefficients.
The moment multiplies under the grouped product $\pr$, and the
moment of $C\ne0$ is strictly positive. Dividing and varying the
moment recovers the Schmidt spectrum. With three parties, one can
still write down a separating family of multiplicative invariants.
The difficulty is that a particular invariant can vanish on the
auxiliary state. Division by its value would discard exactly the
information one wants.

\subsection{The boundary in the number of parties}

All Hilbert spaces below are finite dimensional over $\C$, and the
parties are labelled. Tensors to be compared have identical lists of
local dimensions unless a filter between different formats is
specified. Write $A\lu B$ for equivalence by a product of unitaries,
one per party. Thus a scalar phase can be absorbed at one party.
For $A\in\bigotimes_i H_i$ and $C\in\bigotimes_i K_i$, the grouped
product belongs to
\[
             A\pr C\in\bigotimes_i(H_i\otimes K_i).
\]
We use $A^m$ for a grouped power, with $A^0$ the scalar unit. No
restriction on a unitary of $H_i\otimes K_i$ is implicit.

\begin{theorem}[Cancellation]\label{th:main}
For three parties, arbitrary tensors $A,B$ of the same format and
every nonzero $C$ satisfy
\[
                A\pr C\lu B\pr C\quad\Longrightarrow\quad A\lu B.
\]
For any number of parties the conclusion holds when $C$ is a
product of states each supported on at most three parties. The
supports may overlap in any way.
\end{theorem}

Here a factor supported on a set of parties has a one-dimensional
register at each other party. The extension to overlapping supports
will use cancellation for ordered lists with a common tuple of
unitaries. This matters even when just one additional party is
present, since all the slices indexed by that party must transform
by the same maps.

\begin{theorem}[Four parties]\label{th:four}
Put $d=2^{24}$. There are four-party unit vectors $X,Y$ with local
dimensions $d$ and $d^2$, respectively, at every party, such that
every two-party reduction of each state is maximally mixed and
\[
       X^{2m+1}\lu Y^m\pr X,\qquad X^{2m}\not\sim_{\mathrm{LU}} Y^m
                       \quad(m\ge1).
\]
For integers $a,b\ge1$ the exact filtering criteria are
\begin{align*}
           X^a\longrightarrow Y^b &\quad\Longleftrightarrow\quad a\ge 2b+1,\\
           Y^a\longrightarrow X^b &\quad\Longleftrightarrow\quad 2a\ge b+1.
\end{align*}
They are unchanged if one asks only for squared fidelity strictly
greater than $99/100$.
\end{theorem}

An arrow means a product of linear maps with nonzero output
proportional to the target. In the approximate version the fidelity
of the output $v$ with a unit target $w$ is
$|\ip{w}{v}|^2/\|v\|^2$. Each map can be rescaled to a contraction.
There is no lower bound on success probability. A borrowed system
in the first assertion is returned exactly. The filtering thresholds
in the second assertion concern transformations without that system.

Taking $A=X^2$, $B=Y$ and $C=X$ gives the failure of cancellation.
Adding trivial parties propagates failure to every higher order.
The two examples agree on the singular values of every flattening
and on all ordinary tensor spectral points. In particular the
existence of an auxiliary cannot be replaced in this question by
the existence of a separating multiplicative numerical invariant
that is positive everywhere off zero.

\subsection{Limits of invertible changes}

Write $A\leadsto B$ if $B$ is in the closure of the orbit of $A$
under the product of the local general linear groups. We use the
ordinary complex topology. The Zariski closure gives the same set
because the orbit is constructible. In fixed format singular linear
maps can be approximated by invertibles, and an overall scalar may
be placed at one site.

For a tensor $A$ let $\rho_i(A)$ denote the partial trace of
$\ket A\bra A$ onto party $i$. A unit tensor is \emph{balanced} if
$\rho_i(A)=I/\dim H_i$ for all $i$. Semistability means that the
orbit closure under the product of the special linear groups avoids
zero. A semistable tensor is polystable if that orbit is closed.
For a semistable $A$ write $A_0$ for a balanced unit representative
obtained by taking the closed orbit in its special linear orbit
closure and normalizing a minimum-norm vector. Its local unitary
class is intrinsic.

\begin{theorem}[Cancellation in orbit closures]\label{th:git}
Let $B$ be semistable and $C\ne0$. If
$A\pr C\leadsto B\pr C$, then $A$ is semistable. For three parties
one has $A_0\lu B_0$. If in addition either endpoint is polystable,
then $A\leadsto B$. In particular, for balanced three-party unit
vectors the grouped degeneration implies $A\lu B$.
\end{theorem}

The auxiliary state can be unstable and can have unused local
dimensions. A proof using only the closed orbit of $C$ would lose
all information when that orbit is zero. We instead use an optimal
weighted filtration of $C$, take the lowest weight component, and
find a nonzero minimum vector for a smaller group. This yields the
same auxiliary for both $A_0$ and $B_0$. A separate tangent-space
inequality prevents reversal of a strict degeneration.

\subsection{Context and proof dependencies}

Multi-state transformations under local operations and classical
communication were studied by Neven, Gunn, Hebenstreit and Kraus
\cite{neven}. Our equivalence relation uses a single product of
unitaries and our arrows use a single product of linear maps. We do
not classify protocols with classical communication. For local
unitary comparison see Kraus \cite{kraus} and the invariant
descriptions of Rains, Vrana, and Turner and Morton
\cite{rains,vrana,tm}. The use of permutations below is classical.
The extra step is to preserve multiplicativity while moving a given
auxiliary away from the zero sets relevant to division.

For stabilizer states, Bravyi, Fattal and Gottesman \cite{bfg}
gave a three-party decomposition for qubits. Diao's four-party
qubit classification \cite{d4} is particularly relevant here.
A Hilbert space of dimension $2^t$ can carry many choices of Pauli
labels. Our example uses translations of a group of exponent $32$.
The phase space of $t$ qubits has exponent two. Diao's result on
qubit stabilizer states therefore has a different domain.

Diao \cite{d1,d2} derived a conjugate-pair identity and demonstrated
failure of cancellation for a five-cycle. The exact copy thresholds
in Theorem~\ref{th:four} have the same form as in that example.
Our construction replaces the cycle by four coordinates determined
by any pair, with a centralizer obstruction over a ring of mixed
module lengths. Sections~\ref{sec:labels}--\ref{sec:fourproof}
give an exact argument including the lifting and conjugate-pair
identity. Only the uniform high-fidelity assertion uses the
quantitative rigidity estimate of \cite[Corollary 9]{d2}.
The separation between the elementary exact argument and this
external estimate also identifies which conclusions survive without
a uniform estimate.

\section{Multiplicative tests and purification}\label{sec:tests}

\subsection{Permutation contractions}

Use the inner product linear in the second variable. For a positive
integer $s$ and $\pi\in S_s$, the operator $P_\pi$ acts on $H^{\otimes s}$
by putting the old slot $j$ in slot $\pi(j)$. If $\boldsymbol\pi$
is a tuple of permutations, one per party, write $P_{\boldsymbol\pi}$
for their product after regrouping by parties. For a Hermitian
operator $R$ on the tensor product define
\begin{equation}\label{eq:test}
        f_{\boldsymbol\pi}(R)=
              \tr(P_{\boldsymbol\pi} R^{\otimes s}).
\end{equation}
For a vector we abbreviate the same expression on its rank-one
operator by $f_{\boldsymbol\pi}(A)$. These functions can have complex
values. We keep the order of their slots fixed in all products.

\begin{lemma}\label{lem:test}
The tests \eqref{eq:test} are invariant under local unitary
conjugation and multiplicative on grouped products. In each fixed
format they separate the local unitary orbits of Hermitian matrices.
The corresponding vector tests separate vector orbits.
\end{lemma}
\begin{proof}
The same unitary in all $s$ slots commutes with the permutation.
After regrouping, a copy permutation acts on both factors by the
same permutation. Taking traces gives multiplicativity.

For separation, distinct compact orbits admit a continuous function
which is zero on one and one on the other. Approximate that function
uniformly on the union by a real polynomial in the Hermitian matrix
coordinates and average over the compact product of unitary groups.
Taking the error less than $1/3$ gives an invariant polynomial with
different values. Some homogeneous part already distinguishes the
two orbits.

Polarize a homogeneous part of degree $s$ as a real multilinear
form on Hermitian matrices. Its complex multilinear extension is
defined on all complex matrices, since every matrix is the sum of a
Hermitian matrix and $i$ times a Hermitian matrix. The extension
remains invariant. Via the trace pairing the form is represented
uniquely by an operator on the $s$ copies commuting with all local
unitary tensor powers. Schur--Weyl duality on each factor gives the
span of the products $P_{\boldsymbol\pi}$. One may take the factors
successively, expanding in a basis of operators on the remaining
spaces at each step. Linear dependencies among permutations in low
dimensions do not affect the span. On the diagonal the multilinear
form is thus a linear combination of \eqref{eq:test}.

Equality of the rank-one operators after conjugation gives equality
of the vectors up to a phase, which is local. The zero vector is
detected by the test with $s=1$.
\end{proof}

\subsection{The reduction to two matrix factors}

For a three-party vector $A$ let
\[
          R_A=\tr_3(\ket A\bra A)
\]
on the first two parties. In orthonormal bases the flattening of $A$
is a matrix $M$ whose columns are the slices indexed by the third
party. Then $R_A=MM^*$. Two matrices with the same number of
columns and the same product with their adjoints differ by a
unitary on the right. Indeed the map from $M^*x$ to $N^*x$ is
well-defined and isometric if $MM^*=NN^*$, and it extends to a
unitary in the common domain of the two matrices. Transposing the
right action gives the required change on the third party.

It follows that $A\lu B$ precisely when $R_A$ and $R_B$ are
locally unitarily conjugate. Also
\[
                 R_{A\pr C}=R_A\pr R_C.
\]
There is no restriction on how the third party mixes its registers
before taking the partial trace. This reduces three-party
cancellation to the following assertion, in which $\lu$ for matrices
denotes local unitary conjugacy.

\begin{theorem}[Positive matrix cancellation]\label{th:psd}
Let $R,S$ be positive semidefinite matrices on $H_1\otimes H_2$ and
$D\ne0$ positive semidefinite on $K_1\otimes K_2$. Then
\[
              R\pr D\lu S\pr D\quad\Longrightarrow\quad R\lu S .
\]
\end{theorem}

The proof will use the order structure on matrix spaces. In
particular it does not replace a general Hermitian matrix by its
absolute value, which would lose information about its sign.

\section{A deformation of completely positive maps}\label{sec:cp}

\subsection{Covariance and interpolation}

Use the Choi convention \cite{choi}
\[
           R=\sum_{i,j} E_{ij}\otimes \Phi_R(E_{ij})
\]
in a basis of $H_1$. We equip matrix spaces with the
Hilbert--Schmidt inner product $\ip{X}{Y}=\tr(X^*Y)$. The adjoint
of a map in this inner product is denoted by a star. Recall that a
linear map $\Phi$ is completely positive if every amplification
$\mathrm{id}_{M_n}\otimes\Phi$ preserves positive semidefiniteness.
Here $R\ge0$ gives a sum of maps $X\mapsto V X V^*$ by writing $R$
as a sum of vector outer products and reshaping each vector into a
matrix $V$ whose $i$th column is its $i$th slice. In particular
$\Phi_R$ and its adjoint are completely positive. Conversely,
applying an amplification to the outer product of $\sum_i e_i\otimes e_i$
gives the Choi matrix.

For each integer $t\ge0$ let $R[t]$ have map
\begin{equation}\label{eq:path}
             \Phi_{R[t]}=\Phi_R(\Phi_R^*\Phi_R)^t.
\end{equation}
Thus $R[0]=R$. Composition preserves complete positivity. If the
two local unitaries are $U,V$, the map of the conjugated matrix is
\[
             \Ad_V\circ\Phi_R\circ\Ad_{U^{\mathsf T}},
            \qquad \Ad_W(X)=WXW^*.
\]
Both outer maps are Hilbert--Schmidt unitaries. Taking the adjoint
and composing shows that \eqref{eq:path} transforms by the same
rule. Moreover, under the usual identifications the grouped Choi
matrix corresponds to a tensor product of maps. Therefore
\[
                       (R\pr D)[t]=R[t]\pr D[t].
\]

\begin{lemma}\label{lem:vander}
For a fixed test $f$ the sequence $f(R[t])$ is a finite sum of
sequences $\lambda^t$ with $\lambda>0$, with complex coefficients.
Equality of two such sequences on a tail implies equality at $0$.
\end{lemma}
\begin{proof}
Write the spectral resolution of $\Phi_R^*\Phi_R$ as
$\sum_{\lambda>0}\lambda E_\lambda$ on the complement of its
kernel. The kernel is killed by $\Phi_R$ itself. Hence
$\Phi_{R[t]}=\sum_{\lambda>0}\lambda^t\Phi_R E_\lambda$ even when
$t=0$. Taking the Choi matrix is linear and the contraction is
polynomial. Its bases are products of the positive eigenvalues.
For a difference collect equal bases. If $h$ different bases remain,
the values at $t_0,\ldots,t_0+h-1$ are obtained by a Vandermonde
matrix times a nonsingular diagonal matrix. Their vanishing forces
all coefficients to vanish.
\end{proof}

It is enough, for each fixed pair of permutations, to show that
$f(D[t])\ne0$ for all large $t$. The value of $t$ may depend on
the pair. We first analyze the top singular space of the map of
$D$. A completely positive orthogonal projection need not be a
unital conditional expectation, so we record the precise form
that will be used.

\subsection{Orthogonal completely positive projections}

\begin{lemma}\label{lem:projection}
Let $P$ be a completely positive Hilbert--Schmidt orthogonal
projection on $M_n(\C)$. Up to unitary change of coordinates, there
is an orthogonal decomposition into a possibly unused summand and
spaces $\C^{r_\alpha}\otimes\C^{m_\alpha}$ such that
\[
       \im P= 0\oplus\bigoplus_\alpha
           \{X_\alpha\otimes h_\alpha:X_\alpha\in M_{r_\alpha}(\C)\},
        \qquad h_\alpha>0,\quad \tr(h_\alpha^2)=1 .
\]
\end{lemma}
\begin{proof}
Let $H=P(I)$. For Hermitian $Y$ we have
$-\|Y\|H\le P(Y)\le\|Y\|H$ by positivity, where the norm is the
matrix operator norm. Both bounding positive differences vanish
as quadratic forms on $\ker H$, and therefore annihilate that
kernel. All outputs are supported on $\supp H$. Since $P=P^*$,
input blocks orthogonal to matrices on this support are killed.
Discard the zero block. If the support is empty we are done.

On the support $H$ is invertible. The map
\[
        E(X)=H^{-1/2}P(H^{1/2}XH^{1/2})H^{-1/2}
\]
is unital, completely positive and idempotent. The functional
$\varphi(X)=\tr(H^2 X)$ is faithful and invariant under $E$. In
fact, using $P(H)=H$ and self-adjointness gives
\[
 \varphi(E(X))
   =\tr(H P(H^{1/2}XH^{1/2}))
   =\tr(H H^{1/2}XH^{1/2}).
\]
For a fixed point $X$ of $E$, the Schwarz inequality gives
$E(X^*X)-X^*X\ge0$. Its value under $\varphi$ vanishes, so it is
zero. The same holds for $XX^*$. To spell out the equality step,
apply Schwarz to $X+zY$. The constant term in the positive
difference is zero and the linear terms must vanish on every
vector, by varying the phase of $z$ and taking $|z|$ small. This
gives $E(X^*Y)=X^*E(Y)$, and using $X^*$ and adjoints gives both
module identities. This is the multiplicative domain argument of
\cite{schwarz}.

The fixed points form a unital star algebra. In a unitary basis it
is $\bigoplus_\alpha M_{r_\alpha}\otimes I_{m_\alpha}$ by the
structure of finite-dimensional star algebras. Concretely, the
minimal central projections split the representation into blocks,
and matrix units inside a block identify its equal-dimensional
multiplicity spaces. Bimodularity kills off-diagonal blocks. In a
single block $E(I\otimes Y)$ commutes with the whole matrix factor
and lies in that factor, hence is scalar there. Positivity and
unitality give a density matrix $s_\alpha$ with
\[
          E(X\otimes Y)
             = X\otimes I_{m_\alpha}\,\tr(s_\alpha Y).
\]
Invariance of $\varphi$ on off-diagonal inputs forces $H^2$ to
be block diagonal. Invariance on elementary tensors then gives
\[
                  H^2=\bigoplus_\alpha d_\alpha\otimes s_\alpha ,
\]
where $d_\alpha$ is the partial trace of the corresponding block
over the second factor. Indeed the two sides pair equally with all
$X\otimes Y$. Invertibility implies strict positivity of both
matrices in each tensor product. Finally the image of $P$ is the
image of $E$ multiplied on both sides by $H^{1/2}$. The first factor
still runs through the entire matrix space and the second is
$h_\alpha=s_\alpha^{1/2}$. The trace normalization follows.
\end{proof}

\subsection{Positivity on the top singular space}

Normalize a nonzero completely positive map $\Phi$ by a positive
scalar so that its operator norm between the two Hilbert--Schmidt
spaces is one. Define
\[
 P=\lim_{t\to\infty}(\Phi^*\Phi)^t,\qquad
 Q=\lim_{t\to\infty}(\Phi\Phi^*)^t,\qquad W=\Phi P.
\]
Then $P,Q$ are completely positive orthogonal projections. The map
$W$ is a partial isometry with $W^*W=P$, $WW^*=Q$. The two ranges
can have quite different multiplicity spaces.

\begin{lemma}\label{lem:top}
In suitable local unitary coordinates the Choi matrix of $W$ is
entrywise nonnegative and has a strictly positive diagonal entry.
In particular all of its permutation contractions are strictly
positive.
\end{lemma}
\begin{proof}
Let $J_P$ denote the embedding of the direct sum of matrix spaces
in Lemma~\ref{lem:projection} into the original matrix space,
sending $(X_\alpha)$ to $\bigoplus_\alpha X_\alpha\otimes h_\alpha$
with zeros elsewhere. It is a Hilbert--Schmidt isometry. Both
$J_P$ and $J_P^*$ are completely positive, as can be seen by
diagonalizing each $h_\alpha$ and writing the adjoint as a sum of
positive multiples of compressions. Use the analogous $J_Q$ and
consider
\[
                      F=J_Q^* W J_P .
\]
It is a surjective Hilbert--Schmidt isometry between direct sums of
matrix spaces. It and its inverse $J_P^*W^*J_Q$ are completely
positive. We verify that this forces a star isomorphism.

The extreme rays of the positive cone of a direct sum of matrix
algebras are generated by rank-one projections on single summands.
This follows by spectral decomposition, and conversely every
positive decomposition of a rank-one projection stays on its
support. The generators of Hilbert--Schmidt norm one are the
projections themselves. $F$ carries each such projection to one of
the same kind and preserves orthogonality. A complete orthogonal
family stays complete, since an extra rank-one projection would
pull back to an extra orthogonal projection in the domain. Hence
$F$ is unital. Schwarz for $F$ and for its unital inverse gives
\[
    X^*X\ \ge\ F^{-1}(F(X)^*F(X))\ \ge\ X^*X .
\]
The equality argument of Lemma~\ref{lem:projection} gives
multiplicativity. The minimal central projections thus match, and
on each pair of matched full matrix factors the map is a unitary
change of basis. For example, the images of a system of matrix
units determine such a basis by applying the images of the first
column to a unit vector in the first diagonal range.

Now $W=J_Q F J_P^*$. Absorb these basis changes and diagonalize
both positive multiplicity matrices within each matched block.
Input unitary conjugations correspond to transposed changes on the
first Choi factor, which are still unitary. The map on a block is
\[
           X\otimes Y\longmapsto
               X\otimes h'_\alpha\,\tr(h_\alpha Y).
\]
Off-block terms and unused directions give zero. Up to reordering
factors the Choi block is the outer product of
$\sum_{j=1}^{r_\alpha}e_j\otimes e_j$ with itself, tensored with
$h_\alpha^{\mathsf T}\otimes h'_\alpha$. All entries are
nonnegative. At least one block is present and contributes a
positive diagonal entry.

In the trace of any permutation product, every term is now a
product of nonnegative entries. Repeating the same positive
diagonal entry in every copy gives a positive term, since every
permutation fixes a constant string. This proves strict positivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:psd}]
Apply Lemma~\ref{lem:top} to the positively rescaled map of $D$.
The corresponding deformed Choi matrices converge to the Choi
matrix of $W$. Consequently for each fixed test $f$ their values
are nonzero for all large $t$. Positive rescaling of $D$ by a
factor $c$ scales $D[t]$ by $c^{2t+1}$, so the same nonvanishing
holds without rescaling.

By covariance of \eqref{eq:path}, multiplicativity and the assumed
equivalence we have
\[
       \big(f(R[t])-f(S[t])\big) f(D[t])=0\qquad(t\ge0).
\]
Divide on the tail and apply Lemma~\ref{lem:vander} at $t=0$.
This proves $f(R)=f(S)$ for every test. Apply
Lemma~\ref{lem:test}.
\end{proof}

Purification in Section~\ref{sec:tests} proves the three-party
assertion of Theorem~\ref{th:main}. A useful feature is that
Lemma~\ref{lem:top} used no hypothesis of simplicity of the top
singular value. For instance the identity map on a full matrix
algebra has the entire space as its top singular space. The
maximally entangled Choi vector in the proof covers this case
without choosing one distinguished singular vector.

\begin{cor}[Unique roots]\label{cor:roots}
If $A^r\lu B^r$ for three-party tensors of the same format and an
integer $r\ge1$, then $A\lu B$.
\end{cor}
\begin{proof}
Handle zero separately. Form the direct sum at all parties
\[
         C=\bigoplus_{j=0}^{r-1} A^j\pr B^{r-1-j}.
\]
On multiplying by $A$ or $B$, the intermediate summands match by
reordering registers. The endpoints match by hypothesis. Permuting
the local summands in parallel and applying the block unitaries
therefore gives $A\pr C\lu B\pr C$. Cancellation yields the result.
\end{proof}

\section{Auxiliary systems on overlapping sets}\label{sec:overlap}

\subsection{Simultaneous cancellation}

Call $C\ne0$ cancellable on its given parties if one may cancel it
from local unitary equivalences for all matching formats there.
To add a party one must first strengthen a single comparison to
comparison of tuples. Pointwise equivalence of all linear
combinations alone would not establish the required common
unitary. We give the test tensors their own local registers.

\begin{prop}\label{prop:tuple}
Suppose $C$ is cancellable on $k$ parties. Let $(A_i)_{i=1}^m$ and
$(B_i)_{i=1}^m$ be two ordered families in the same $k$-party
space. If one tuple of unitaries takes $A_i\pr C$ to $B_i\pr C$
for every $i$, one tuple of local unitaries takes $A_i$ to $B_i$
for every $i$.
\end{prop}
\begin{proof}
For any family of $k$-party tensors $(T_i)$ in another common
format set
\[
                 L(A,T)=\sum_i A_i\pr T_i.
\]
Extending the given maps by identities and regrouping yields an
equivalence between $L(A,T)\pr C$ and $L(B,T)\pr C$. Cancel $C$.

For $I=(i_1,\ldots,i_s)$ write $A_I=A_{i_1}\otimes\cdots\otimes A_{i_s}$.
For a tuple of permutations put
\[
               K_{\boldsymbol\pi}(A)_{I,J}
                 =\ip{A_J}{P_{\boldsymbol\pi} A_I}.
\]
The contraction of $L(A,T)$ expands as
\[
              \sum_{I,J} K_{\boldsymbol\pi}(A)_{I,J}
                              K_{\boldsymbol\pi}(T)_{I,J}.
\]
It equals the corresponding expression for $B$. In orthonormal
bases take first $T_i=\overline{A_i}$, then $T_i=\overline{B_i}$.
The permutations are real. Subtracting the two equalities gives
\[
              \sum_{I,J}
              |K_{\boldsymbol\pi}(A)_{I,J}
                -K_{\boldsymbol\pi}(B)_{I,J}|^2=0 .
\]

The labelled contractions separate simultaneous orbits. Indeed
polynomial approximation and averaging apply to the direct sum of
$m$ copies just as in Lemma~\ref{lem:test}. Invariant polynomials
in vector entries and conjugates need only have components of equal
degrees in the two types of entries, by averaging the common phase.
Polarization at bidegree $(s,s)$ gives an operator on $s$ copies,
with the list labels as additional indices. Each fixed pair of
label strings selects a block commuting with the local tensor
powers. Schur--Weyl duality expresses that block as a combination
of permutation products. Thus the labelled contractions tested
above span all necessary invariants.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
Add one-dimensional registers to $C$ at any number of new parties.
In an equivalence of grouped products the maps on the new parties
are ordinary local unitaries on the compared states. Absorb their
inverses in $B$. Slice the two states in a common product basis at
the new parties. The remaining maps witness equivalence of all
corresponding slices multiplied by $C$, simultaneously. Apply
Proposition~\ref{prop:tuple}, reassemble the slices, and restore
the absorbed maps. This proves cancellability on the enlarged set.

A state on fewer than three parties can first be padded to three
parties by dimensions one, where cancellation is known. The
scalar maps at the padding sites can be absorbed at an active
site. Finally cancel each auxiliary factor in turn, grouping the
remaining factors into the compared states. This allows an arbitrary
number of shared sites between successive factors.
\end{proof}

\begin{example}
Suppose a four-party auxiliary is built from independent states on
$123$, $234$, $134$ and $12$. Even if the second laboratory acts
by one unitary on the registers of all three factors meeting it and
on its original input, the auxiliary is cancellable. This rules out
any such decomposition, even up to local unitaries, for the
auxiliary $X$ in Theorem~\ref{th:four}. If it admitted the
decomposition, we could absorb the decomposing unitaries on both
sides and apply the theorem just proved.
\end{example}

\subsection{What a minimal auxiliary must look like}

There is a further restriction on auxiliary states at any number of
parties. Fix two unit states $A,B$ and suppose $A\pr C\lu B\pr C$.
Compress local spaces of $C$ to their one-party supports. This
preserves the comparison, since the support on each grouped party
is a tensor product of the separate supports. Equivalences restrict
to those supports and may be extended arbitrarily on unused
orthogonal complements of equal dimensions. Take an auxiliary whose
dimension tuple is minimal for coordinatewise comparison. Such a
tuple exists below each given one.

Across a bipartition write a Schmidt expansion
$Z=\sum_j s_j u_j\otimes v_j$, listing only positive $s_j$. Define
\[
                   D_t(Z)=\sum_j s_j^t u_j\otimes v_j
                         \qquad(t\in\R).
\]
The paired sum on a repeated singular space is basis independent.
No zero term is inserted at $t=0$ or for negative $t$. The operation
is equivariant for local unitaries and respects grouped products by
the product Schmidt decomposition.

\begin{lemma}\label{lem:schmidtpowers}
For the same $A,B$, each $D_t(C)$ is an auxiliary. So are the two
limits obtained by normalizing and sending $t$ to positive or
negative infinity.
\end{lemma}
\begin{proof}
For each permutation test $f$ one has
\[
      \big(f(D_t(A))-f(D_t(B))\big) f(D_t(C))=0.
\]
The terms are real analytic in $t$, being finite sums of
exponentials. If $f(A)\ne f(B)$ the first factor is nonzero near
$t=1$, hence the second vanishes identically. For the other tests
$f(A)f(D_t(C))=f(B)f(D_t(C))$ already. Separation proves the
assertion. Normalization by a nonzero scalar preserves the
comparison, and continuity of each test gives the limit statements.
\end{proof}

\begin{prop}\label{prop:min}
Every minimal auxiliary, normalized to unit length, is balanced.
For every cut $I\mid I^c$, let $P_s$ be the left singular projector
for a distinct positive Schmidt coefficient $s$, of rank $r_s$.
If $c_i$ is the local auxiliary dimension at $i$, then
\begin{equation}\label{eq:blocks}
        \tr_{I\setminus\{i\}} P_s=\frac{r_s}{c_i}I_{c_i}
                       \qquad(i\in I).
\end{equation}
The analogous assertion holds on the other side.
\end{prop}
\begin{proof}
On a one-party cut, the normalized limit for $t\to+\infty$ retains
only the top Schmidt block. If there were two distinct positive
coefficients, the local support would shrink, contrary to
minimality. Hence all one-party spectra are flat. On any cut every
$D_t(C)$ also has minimal dimensions since it lies in the original
spaces. Its normalized one-party reductions are therefore scalar.
The reduction onto $I$ before normalization is
$\sum_s s^{2t}P_s$. Tracing further and using the squared norm
$\sum_s s^{2t}r_s$ gives
\[
     \sum_s s^{2t}\left(\tr_{I\setminus\{i\}}P_s
                       -\frac{r_s}{c_i}I_{c_i}\right)=0.
\]
Vandermonde inversion proves \eqref{eq:blocks}.
\end{proof}

Thus each individual Schmidt block is balanced after normalization,
even for an interior singular value. The auxiliary property was
proved for the extreme blocks. Formula \eqref{eq:blocks} alone
does not give that property for interior blocks.

\section{Orbit dimensions and optimal weights}\label{sec:optimal}

We now prove Theorem~\ref{th:git}. We first record a monotonicity
statement valid in all orders. Then we construct flags for the
auxiliary state without assuming that it has a nonzero closed
special linear orbit in its closure.

\subsection{A strict orbit drop persists}

For a nonzero tensor $Z$ let $\delta(Z)$ be the complex dimension
of its affine product-$\GL$ orbit, and let $L_i(Z)$ be the image of
$\End(H_i)$ acting on the $i$th factor of $Z$, with the identity
on all other factors. Define
\[
                   c(Z)=\dim\bigcap_i L_i(Z).
\]
The intersection contains $Z$. For any number of parties one has
the following quantitative lower bound.

\begin{prop}\label{prop:drop}
If $A\leadsto B$ with both tensors nonzero, then for every $C\ne0$
\[
 \delta(A\pr C)-\delta(B\pr C)
       \ \ge\ c(C)\big(\delta(A)-\delta(B)\big).
\]
In particular, if the orbits of $A,B$ differ, the grouped products
also lie in different orbits.
\end{prop}
\begin{proof}
The tangent space to the orbit at $Z$ is $\sum_i L_i(Z)$ by
differentiation. Complex algebraic group orbits are smooth, so
its dimension is $\delta(Z)$. Endomorphisms of a tensor product
are spanned by products of endomorphisms. Consequently, after
regrouping,
\[
               L_i(Z\pr C)= L_i(Z)\otimes L_i(C).
\]
Put $J=\bigcap_i L_i(C)$ and choose a linear complement $W$ in
the ambient tensor space of $C$. Every $L_i(C)$ splits into $J$
and $W\cap L_i(C)$. Summing the tangent spaces gives
\[
 \delta(Z\pr C)=c(C)\delta(Z)+
             \dim\sum_i L_i(Z)\otimes(W\cap L_i(C)).
\]
The last term is a rank of a matrix with entries linear in $Z$.
Take columns from fixed bases of the local endomorphisms acting
on $Z$, tensored with fixed bases of the indicated intersections.
This rank is constant on the orbit and cannot increase in its
closure. Subtracting the formulas gives the inequality. Every
orbit on the boundary has smaller dimension, since the orbit is
open in its irreducible closure. This gives strictness.
\end{proof}

\subsection{Weights adapted to an arbitrary auxiliary}

Write $a_i=\dim H_i$ for the compared dimensions. On tuples of
real diagonal matrices on the auxiliary spaces $K_i$ use the scalar
product
\[
              \ip{u}{v}_a=\sum_i a_i\tr(u_i v_i).
\]
A coordinate $J=(j_1,\ldots,j_k)$ in a product basis has weight
$p_J(u)=\sum_i u_{i,j_i}$. Identify this linear functional with
its representing vector in the displayed inner product. For
each product basis of $C$, take the convex hull of the weight
vectors for its nonzero coordinates and its point nearest zero.
Choose a basis maximizing the squared norm of that nearest point.
There are only finitely many possible supports, so the maximum is
attained even though the bases range over general invertible
changes. Call the point $w$ and its squared norm $b$. A scalar
direction takes a strictly positive constant value on all coordinate
weights, so $b>0$. The entries of $w$ are rational because the
nearest point is the orthogonal projection of zero on the affine
span of the smallest face containing it, with rational data.

We may replace $C$ by an invertibly equivalent tensor so that the
chosen basis is the reference orthonormal basis. This operation
preserves the grouped degeneration, by applying the same invertible
changes to source and target. The projection inequality and the
maximization show respectively that
\begin{align}
      p_J(w)&\ge b\quad\text{on the chosen support},\label{eq:chosen}\\
      \min_{J\in\supp C}p_J(u)&\le\sqrt b\,\|u\|_a
                         \quad\text{in every product basis}.\label{eq:every}
\end{align}
For the second inequality, evaluate $u$ at the nearest point of
the support hull in the chosen test basis and apply Cauchy--Schwarz.
Let $C_*$ be the component of $C$ of weight exactly $b$. It is
nonzero since $w$ itself is a convex combination of supported
weights and its pairing with itself is $b$.

Let $L_w$ be the product of general linear groups on the eigenspaces
of all $w_i$. A block basis means one obtained by changes in this
group. We need the following property under every such change.

\begin{lemma}\label{lem:blockhull}
In every block basis the support hull of $C_*$ contains $w$.
\end{lemma}
\begin{proof}
Otherwise strict separation in that basis gives a direction $v$
with $p_J(v)>\ip{w}{v}_a$ on the support of $C_*$. Block changes
preserve each total weight, so the minimum of $p_J(w+\epsilon v)$
on the support of $C$ for small positive $\epsilon$ is attained
among terms of $C_*$. Its value is at least
$b+\epsilon(\ip{w}{v}_a+\eta)$ for some $\eta>0$. But
\[
            \sqrt b\,\|w+\epsilon v\|_a
             = b+\epsilon\ip{w}{v}_a+O(\epsilon^2),
\]
contrary to \eqref{eq:every}.
\end{proof}

\subsection{A nonzero graded representative}

For each eigenvalue $\lambda$ of $w_i$ let $g_{i,\lambda}$ denote
the corresponding block of an element of $L_w$. Choose a positive
integer $N$ clearing all denominators in $a_i\lambda$. Let $K_w$
be the identity component of the kernel of the character
\[
        g\longmapsto\prod_{i,\lambda}
                       \det(g_{i,\lambda})^{N a_i\lambda}.
\]
This is a connected reductive group. It contains the product of
the special linear groups of the blocks and its remaining connected
central part is a torus. Its Lie algebra is cut out by the linear
equation $\sum_i a_i\tr(w_i v_i)=0$. We take the identity component
so that Lie algebra inclusions of the connected groups used below
suffice.

\begin{lemma}\label{lem:graded}
The closure of $K_w C_*$ avoids zero. A vector there of minimum
norm, after normalization to a unit vector $D$, has reductions
\[
                         \rho_i(D)=a_i w_i.
\]
\end{lemma}
\begin{proof}
Suppose a sequence of block changes sends $C_*$ to zero. Take
singular value decompositions in all blocks. The logarithms $v$
of the singular values satisfy $\ip{w}{v}_a=0$ by taking absolute
values of the character. Pass to a subsequence on which the right
unitary factors converge. The nonzero coordinates of the limiting
rotated $C_*$ are uniformly bounded away from zero on that
subsequence after discarding finitely many terms. By
Lemma~\ref{lem:blockhull}, for each $v$ some such coordinate has
$p_J(v)\ge0$. Its modulus cannot shrink under the diagonal factor,
and the left unitary preserves the norm. This contradicts convergence
to zero.

A minimum exists by closedness and compactness of bounded closed
sets. All terms of $D$ still have total weight $b$. Two indices
of different weights on a given leg cannot occur with identical
complementary indices. Hence each $\rho_i(D)$ is block diagonal.
Differentiating squared norm at the minimum along any Hermitian
block direction $(v_i)$ in the Lie algebra gives
\[
                 \sum_i\tr(\rho_i(D)v_i)=0 .
\]
The annihilator of this hyperplane consists of scalar multiples
of $(a_i w_i)_i$. On pairing with $w$ the left side for the
densities gives $b$ by the weight condition and unit norm, and
the tuple $(a_i w_i)_i$ also gives $b$. The multiple is one.
\end{proof}

\section{Recovering the closed orbits}\label{sec:closure}

\subsection{The invariant-theoretic inputs}

We specify the facts about affine actions used in this section. For
a complex reductive group acting linearly, each orbit closure
contains a unique closed orbit. Polynomial invariants separate
disjoint closed orbits. In particular, if zero is absent from the
closure, some positive-degree homogeneous invariant is nonzero at
the given vector. These are the affine quotient statements of
geometric invariant theory \cite{git}. For a group stable under
adjoints, with the chosen unitary structure, the affine
Kempf--Ness theorem \cite{kn} identifies closed orbits with orbits
containing a vector critical for norm squared. All such minimum
vectors in one orbit differ by a compact group element. Criticality
can be checked against Hermitian elements of the Lie algebra,
since skew-Hermitian directions preserve norm. In the tensor
representation this check uses the identity
\begin{equation}\label{eq:moment}
   \left.\frac{d}{dt}\right|_{0}
     \big\|(\bigotimes_i \exp(t v_i))Z\big\|^2
                 =2\sum_i \tr(v_i\rho_i(Z))
\end{equation}
for Hermitian $v_i$. For the product of special linear groups the
test directions are all traceless Hermitian tuples. This explains
the use of balanced representatives. For an account of the null
cone in tensor scaling see \cite{scaling}.

All block groups and connected character kernels used below are
stable under adjoints. For the kernels this follows by conjugating
the determinant equation and preserving the identity component.
The use of optimal flags is related to Kempf's theory
\cite{kempf}. We give the comparison and uniqueness arguments for
the actual weighted flags here to keep track of the dimensions
$a_i$ and of the change from auxiliary to grouped spaces.

\subsection{Passing to grouped spaces}

Set $z_i=I_{H_i}\otimes w_i$. Use the ordinary sum of trace inner
products on the grouped spaces, so that
\[
            \|z\|^2=\sum_i\tr(z_i^2)
                     =\sum_i a_i\tr(w_i^2)=b.
\]
Write $L_z$ for the block group of the $z_i$ and $K_z$ for the
connected character kernel defined as for $w$, now with all
dimension weights equal to one. We can increase the common
denominator $N$ so that all $N\lambda$ are integral. For a
semistable $T$ the closure of $K_z(T\pr C_*)$ contains a
nonzero multiple of
\begin{equation}\label{eq:critical}
                            T_0\pr D.
\end{equation}
Indeed the product special linear action on $T$ lifts to $K_z$,
since the determinant of $g_i\otimes I$ on a block is a power
of $\det g_i$. For $I\otimes h_i$ the block determinant is
$\det(h_{i,\lambda})^{a_i}$. This gives precisely the auxiliary
character used to define $K_w$. Both lifts are connected and
commute. Apply the two sequences approaching the minimum vectors
before normalizing them. The product of the two scalar factors is
nonzero. By Lemma~\ref{lem:graded}, the unit vector
\eqref{eq:critical} has reductions
\[
           (I_{H_i}/a_i)\otimes(a_i w_i)=z_i.
\]
Consequently every multiple of this vector is critical for $K_z$
by \eqref{eq:moment}. Its orbit is closed. Uniqueness of the
closed orbit gives
\begin{equation}\label{eq:nozero}
                0\notin\overline{K_z(T\pr C_*)}.
\end{equation}

In every block basis the convex hull of the weight vectors of
$T\pr C_*$ contains $z$. Otherwise, as before, a diagonal block
direction $v$ strictly separates the supported weights from $z$.
The direction
\[
                  v'=v-\frac{\ip{v}{z}}{b}z
\]
is orthogonal to $z$ and all supported evaluations on $v'$ are
strictly positive, since the total $z$-weight is $b$. The block
changes $\exp(-t v')$ lie in $K_z$ and send the tensor to zero as
$t\to+\infty$. Using a different block basis causes no difficulty
since $K_z$ is normal in $L_z$. This contradicts \eqref{eq:nozero}.

\subsection{Uniqueness and transport of flags}

A weighted flag on a space is a decreasing filtration by subspaces
with a real weight on each nonzero successive quotient. In a
splitting basis the subspace $F^{\ge r}$ is spanned by the basis
vectors of weight at least $r$. The squared norm of a tuple of
flags is the sum of all squared weights with multiplicities.
For a vector in the tensor product, the smallest supported total
weight is intrinsic. In fact the subspace of vectors of minimum
weight at least $r$ is
\[
       \sum_{\lambda_1+\cdots+\lambda_k\ge r}
         F_1^{\ge\lambda_1}\otimes\cdots\otimes F_k^{\ge\lambda_k}
\]
where the indices run over the weight levels of the individual
flags. This description also proves that, for fixed weights and
multiplicities, the condition on a vector and its flags is closed.
Locally one can choose continuous adapted orthonormal frames by
projecting a fixed frame to the successive orthogonal differences
and orthonormalizing. In such a frame the condition just sets a
fixed list of coordinates to zero.

\begin{lemma}\label{lem:flags}
Let $T$ be semistable. On $T\pr C$ the maximum possible minimum
weight among flag tuples of norm $\sqrt b$ is $b$. The unique
weighted flags attaining it are those of $z$.
\end{lemma}
\begin{proof}
The flags of $z$ have minimum weight $b$ and initial component
$T\pr C_*$. For any competing tuple of weighted flags choose a
basis on each leg splitting both filtrations. To recall why this
is possible, order the two filtrations increasingly as $F_i,G_j$.
In each $F_i\cap G_j$ choose a complement to
\[
       (F_{i-1}\cap G_j)+(F_i\cap G_{j-1}).
\]
Increasing induction in $i+j$ shows that the complement bases up
to $(i,j)$ span $F_i\cap G_j$ and are independent. For independence
the intersection of the two previously spanned subspaces is
$F_{i-1}\cap G_{j-1}$, represented by the common rectangle of
earlier bases. This proves the claim.

Index the simultaneous basis by the original levels of $z$. Its
effect on the associated graded spaces for $z$ is a block change
of basis. Indeed a change adapted to $z$ is block triangular and
the terms strictly raising weight disappear on the graded spaces.
The weight-$b$ component in these coordinates therefore still has
$z$ in its support hull. Let $u$ be the competing weights expressed
in that basis. The minimum over all terms is at most the minimum
over terms at weight $b$ for $z$. By taking the convex combination
giving $z$, this latter minimum is at most
\[
                  \ip{z}{u}\le \|z\|\,\|u\|=b .
\]
Equality requires $u=z$ on the common splitting basis by equality
in Cauchy--Schwarz. The flags and their weights then agree.
\end{proof}

\begin{lemma}\label{lem:semisource}
Suppose $A\pr C\leadsto B\pr C$ and $B$ is semistable. Then $A$
is semistable.
\end{lemma}
\begin{proof}
If $A$ were unstable, the Hilbert--Mumford criterion
\cite{git} would give bases and traceless weights $u_i$ of
strictly positive minimum total weight $\eta$ on $A$. Here one
can also use a singular value argument. Write special linear maps
sending $A$ towards zero in singular value form and take a limit
of their right unitary factors. On every nonzero coordinate of the
limiting rotated $A$ the corresponding product of singular values
must tend to zero. Taking negative logarithms at a sufficiently
late index gives the required weights, with zero sum on each leg.

On the grouped spaces consider $z_i+\epsilon u_i\otimes I$ in
the resulting product bases. The minimum is at least
$b+\epsilon\eta$ for $\epsilon>0$. The squared norm is
$b+O(\epsilon^2)$ since every $u_i$ is traceless. For small
$\epsilon$, rescaling to norm $\sqrt b$ therefore gives minimum
strictly greater than $b$. Fix such weights. Transport the flags
along a sequence effecting the given degeneration. Flag varieties
of fixed type are compact, so a subsequence converges. The closed
condition just proved transfers the same strictly larger lower
bound to $B\pr C$. This contradicts Lemma~\ref{lem:flags}.
\end{proof}

\subsection{Taking the graded limit}

Choose $g_j$ with $g_j(A\pr C)\to B\pr C$ and pass to a subsequence
along which the transported $z$-flags converge. The limit has
minimum at least $b$, so it equals the original $z$-flags by
Lemma~\ref{lem:flags} for $B$. Local unitaries converging to the
identity can take the transported flags back to these fixed flags.
Indeed choose convergent orthonormal frames on each consecutive
orthogonal difference as in the closedness argument. Multiplication
of $g_j$ on the left by these unitaries preserves the limiting
vector. The corrected maps preserve the flags. Taking their
invertible diagonal blocks gives
\begin{equation}\label{eq:gradedlimit}
           B\pr C_*\ \in\ \overline{L_z(A\pr C_*)}.
\end{equation}
In particular we have used only a fixed linear projection onto the
weight-$b$ component after correcting the flags. No convergence of
the individual blocks of $g_j$ is required.

The passage from \eqref{eq:gradedlimit} to the kernel group needs
care with scalars. The central torus acting by a scalar on one
whole leg maps nontrivially to the defining character. Indeed
$a_i\tr w_i=1$ by Lemma~\ref{lem:graded}. The product of this
torus with $K_z$ has full Lie algebra and hence equals the
connected group $L_z$. Write the convergent sequence in
\eqref{eq:gradedlimit} as
\[
                \lambda_j k_j(A\pr C_*),\qquad k_j\in K_z.
\]
By \eqref{eq:nozero} for $A$, the norms without $\lambda_j$ are
bounded below, so the scalars are bounded. A homogeneous $K_z$
invariant of positive degree nonzero at $B\pr C_*$ exists by
\eqref{eq:nozero} for $B$. Its values on this sequence are a
fixed number times that power of $\lambda_j$, so no subsequence
can have $\lambda_j\to0$. We can take a further subsequence with
nonzero limit $\lambda$.

The closure of $K_z(B\pr C_*)$ now lies in the closure of
$K_z(\lambda A\pr C_*)$. The two contain closed orbits through
nonzero multiples of $B_0\pr D$ and $A_0\pr D$, respectively.
Uniqueness makes these orbits the same. By Kempf--Ness, the two
critical vectors differ by a compact group element. Normalizing
and absorbing a phase gives
\begin{equation}\label{eq:closedcompare}
                     A_0\pr D\lu B_0\pr D .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:git}]
Lemma~\ref{lem:semisource} gives semistability. For three parties,
Theorem~\ref{th:main} cancels $D$ in \eqref{eq:closedcompare}.
If $B$ is polystable we have $A\leadsto A_0\lu B_0$ and $B_0$
is in the general linear orbit of $B$. This gives $A\leadsto B$.
If $A$ is polystable the same reasoning yields $B\leadsto A$.
A strict degeneration in this last direction would persist on
multiplication by $C$ by Proposition~\ref{prop:drop}, contradicting
the given comparison in the other direction. Thus the orbits agree.
Balanced unit states are minimum vectors already, so their
normalized representatives belong to their local unitary orbits.
\end{proof}

\begin{cor}\label{cor:power}
In Theorem~\ref{th:git} for three parties one may replace the
hypothesis by $A^m\pr C\leadsto B^m\pr C$ for any $m\ge1$.
\end{cor}
\begin{proof}
If a tensor is unstable, applying a destabilizing special linear
sequence on one copy shows that its power is unstable. If it is
semistable, the balanced closed representative up to a nonzero
scalar is attained in the closure. Taking powers gives a nonzero
critical vector in the special linear orbit closure of the power,
so zero cannot be there. The representative of the power is
therefore the power of the representative up to local unitaries.
Apply Theorem~\ref{th:git} and Corollary~\ref{cor:roots}. As in
the theorem, a polystable target finishes the argument directly.
For a polystable source a strict reverse degeneration would persist
on replacing one copy at a time, by Proposition~\ref{prop:drop},
and then on multiplying by $C$. This is impossible.
\end{proof}

\section{Finite abelian labels and exact local equivalence}\label{sec:labels}

We turn to the obstruction at four parties. It is useful to
separate three steps. We first explain why the local commutation
pairings give a necessary invariant in the special case needed
here. We then give a four-coordinate subgroup whose pairings
prevent a splitting into shifts and phases. Finally we exhibit a
local isometry after one copy is added. This last step gives a
coordinate proof of the conjugate-pair identity used in
\cite{d1,d2}.

\subsection{Phase spaces and joint eigenvectors}

For a finite abelian group $Q$ write $\widehat Q=\operatorname{Hom}
(Q,\Q/\Z)$, use additive notation and put $e(t)=\exp(2\pi i t)$.
The phase space $\pa(Q)=Q\oplus\widehat Q$ has perfect alternating
pairing
\begin{equation}\label{eq:omega}
   \Omega((q,\chi),(r,\psi))=\chi(r)-\psi(q).
\end{equation}
Perfect means that pairing against the first argument identifies
the group with its full character group. On the orthonormal basis
indexed by $Q$ put
\[
           W(q,\chi)\ket x=e(\chi(x))\ket{x+q}.
\]
Then
\[
   W(q,\chi) W(r,\psi)=e(\chi(r)) W(q+r,\chi+\psi).
\]
The commutator is the scalar $e(\Omega((q,\chi),(r,\psi)))$.
All operators except the identity label have zero trace. A
nonzero shift gives no diagonal entries, and for zero shift this
is orthogonality of characters. Thus the Weyl operators give an
orthogonal basis of the full matrix space.

On several parties take direct sums of the phase spaces with the
sum pairing, and product Weyl operators $W(m)$. For any subgroup
$L$ one has
\[
                       |L^\perp||L|=|\pa|,
\]
where $\pa$ denotes the ambient phase space. Indeed the pairing
map onto $\widehat L$ is onto since subgroup characters extend.
One can see extension by adjoining one element $x$ at a time.
If the least positive $h$ with $hx\in L$ is given, choose a
value on $x$ whose $h$-fold multiple is the prescribed value on
$hx$ in $\Q/\Z$. This gives a consistent extension to $L+\Z x$.

Suppose $M=M^\perp$. Its Weyl operators commute and span a
commutative star algebra of dimension $|M|=\sqrt{|\pa|}$, the
Hilbert space dimension. Simultaneous diagonalization identifies
it with the full diagonal algebra. Each common eigenline gives a
unit stabilizer state $Z$. Write $W(m)Z=\gamma_m Z$ for $m\in M$.
Orthogonality gives
\begin{equation}\label{eq:projector}
               \ket Z\bra Z
               =\frac1{|M|}\sum_{m\in M}\overline{\gamma_m}\, W(m).
\end{equation}
The labels fixing the line are exactly $M$, since any such label
must commute with $M$. For a subset $J$ of the parties write
$M[J]$ for the subgroup of elements supported in $J$. Tracing
out its complement in \eqref{eq:projector} retains just the
terms of $M[J]$, with the common factor equal to the reciprocal
of the dimension on $J$. This also proves that the reduction on
$J$ is maximally mixed precisely when $M[J]=0$.

\begin{lemma}[Lifting]\label{lem:lift}
A tuple of group isomorphisms of the local phase spaces preserving
the pairings and carrying $M$ onto $M'$ gives local unitary
equivalence of the corresponding eigenstates, for any choices of
the two eigenlines.
\end{lemma}
\begin{proof}
At one site choose cyclic generators of the translation group and
their dual character generators. The corresponding shifts and
phases generate the matrix algebra. Their defining relations are
the orders of the generators and their pairwise commutators.
Indeed these relations rewrite any word into a scalar times one
ordered monomial per possible label. These monomials are already
a basis in the Weyl representation, so no other relation is needed.

For each generator choose the Weyl operator of its image label.
Its prescribed power is scalar and can be made the identity by
multiplying by a phase. The commutators have been preserved, so
this defines a unital star homomorphism onto the target matrix
algebra. Surjectivity follows because the labels generate. The
matrix dimensions agree by cardinality, and a star isomorphism
of full matrix algebras is unitary conjugation, as seen with
matrix units in Lemma~\ref{lem:top}.

After applying these unitaries, both eigenlines have the same
label subgroup. The quotient of the two eigenvalue functions is
a character since the scalar in the multiplication rule cancels.
It is realized by commutation with an ambient Weyl operator by
the extension property above. Applying that product operator, or
its inverse according to the order of the quotient, matches the
eigenlines. A local phase matches the unit vectors.
\end{proof}

\subsection{Recovering labels from triples}

We need the converse for four parties of equal local dimension
$h$ with maximally mixed two-party reductions. We give its short
exact proof separately from Diao's stronger approximate theorem
\cite[Theorem 8]{d2}. The use of supports and local invariants in
stabilizer comparisons goes back in particular to \cite{vdn}.

\begin{lemma}\label{lem:triple}
Let $Z,Z'$ be such four-party stabilizer states, possibly over
different finite abelian alphabets of order $h$ at each party.
If $Z\lu Z'$, there are local group isomorphisms of the phase
spaces preserving the commutation pairings and taking the label
group of $Z$ to that of $Z'$.
\end{lemma}
\begin{proof}
Write $M$ for the labels of $Z$. Projection to any two
coordinates has trivial kernel because there is no nonzero label
supported on the complementary pair. Both groups have size
$h^4$, so each projection is bijective. For a triple $J$ the
subgroup $M[J]$ consequently projects bijectively to the full
local label group at each member of $J$. To see this, prescribe
one coordinate there and prescribe zero outside $J$. The pair
specifies a unique element.

The three-party reduced operator in \eqref{eq:projector} therefore
has the form
\[
                     \sum_{\ell=1}^{h^2} c_\ell\,
                         E_\ell\otimes F_\ell\otimes G_\ell
\]
where all coefficients are nonzero and the three lists are bases
of their matrix spaces consisting of Weyl operators. Contracting
against arbitrary linear functionals on the third space gives the
span of $E_\ell\otimes F_\ell$. Its nonzero decomposable elements
are exactly the individual lines $\C E_\ell\otimes F_\ell$ with
zero omitted. In the indicated bases the coefficient matrix of a
linear combination is diagonal, with rank the number of nonzero
coefficients. Thus the unordered set of Weyl lines in each of the
first two factors is intrinsic to this tensor. Permuting the
argument recovers the lines in the third factor.

Conjugation by the local unitaries implementing the equivalence
therefore permutes the Weyl lines between source and target at
every party. Products of lines give addition of labels, so each
permutation is a group isomorphism. Operator commutators give
preservation of the pairings. The labels fixing the eigenline
are taken to those fixing the target eigenline, as claimed.
\end{proof}

\subsection{A necessary condition for a subgroup code}

For a subgroup $L\le\bigoplus_i Q_i$ let its code state be the
uniform sum of the basis vectors labelled by $L$, normalized by
$|L|^{-1/2}$. Its stabilizer labels are exactly
$L\oplus L^\circ$, where $L^\circ$ is the annihilator among the
phase characters. Translations by $L$ fix the state, phases in
$L^\circ$ fix it, and their product subgroup has the required
size. Projection to the translation component on every site
preserves this joint label subgroup. The local projection
$E(q,\chi)=(q,0)$ satisfies
\begin{equation}\label{eq:half}
                \Omega(Eu,v)+\Omega(u,Ev)=\Omega(u,v).
\end{equation}
This is immediate from \eqref{eq:omega} and makes sense also at
even exponent where division by two is unavailable.

Consequently, if a four-party state as in Lemma~\ref{lem:triple}
is locally unitarily equivalent to a subgroup code, its labels
admit local additive endomorphisms $F_i$ preserving the joint
subgroup and satisfying \eqref{eq:half} in their own pairings.
Indeed maximal mixing passes to the code by local equivalence,
so Lemma~\ref{lem:triple} transports the coordinate projections
back to the original labels. This is the necessary condition of
\cite[Proposition 10]{d2} in our setting. We shall rule out even
endomorphisms satisfying these requirements without requiring
$F_i^2=F_i$.

\section{A symplectic module at the prime two}\label{sec:module}

\subsection{The alternating form and its endomorphism}

Put $R=\Z[\alpha]$ with $\alpha^2+\alpha+1=0$ and let
$R_n=R/2^nR$. Thus $R_1=\F_4$. The field trace on $\Q(\alpha)$
will be denoted by $\mathrm{tr}_R$. Relative to the basis
$1,\alpha$ the integral trace form has matrix
\[
                         \begin{pmatrix}2&-1\\-1&-1\end{pmatrix}.
\]
Its determinant is $-3$, a unit at two. Consequently the pairing
$\mathrm{tr}_R(xy)/2^n$ modulo integers is perfect on $R_n$ as
an additive group. The expression means that we take arbitrary
integral lifts before evaluating the trace.

Take four internal summands numbered $0,1,2,3$ with lengths
\[
 n_0=3,\qquad n_1=1,\qquad n_2=3,\qquad n_3=5,\qquad
 V=\bigoplus_{j=0}^3 R_{n_j}^{\,2}.
\]
The two entries in each summand are written as a column. On $V$
define the perfect alternating pairing
\begin{equation}\label{eq:traceform}
       \omega(v,w)=\sum_{j=0}^3
             \frac{\mathrm{tr}_R(\det(v_j,w_j))}{2^{n_j}}
                            \pmod{\Z}.
\end{equation}
We use $\dagger$ for the adjoint defined by
$\omega(Bv,w)=\omega(v,B^\dagger w)$. It exists for every
additive endomorphism by perfection. For an $R$-linear matrix on
a single rank-two block this adjoint is the ordinary adjugate,
because $\det(Bx,y)=\det(x,\adj(B)y)$. In particular scalars
are self-adjoint, including $\alpha$. The trace is applied to a
bilinear determinant, with no field conjugation of either entry.

Let $M_1,M_2,M_3$ have zero second column and first columns
$(1,1)^{\mathsf T},(1,0)^{\mathsf T},(0,1)^{\mathsf T}$,
respectively. Define $N$ by its only nonzero blocks
\begin{equation}\label{eq:N}
        N_{0j}=2^{3-j} M_j,\qquad
        N_{j0}=2^{n_j-j}\adj(M_j)\qquad(1\le j\le3).
\end{equation}
These maps are well-defined on the quotients. The source lengths
of the two maps are $n_j$ and $3$, respectively, both at least
$j$. Multiplication by the indicated power of two thus kills any
ambiguity modulo the target modulus. Dividing by that modulus in
\eqref{eq:traceform} gives the same denominator $2^j$ in both
directions. The adjugate identity proves $N=N^\dagger$.
Furthermore $\omega(v,Nv)=0$ since the two opposite contributions
for each $j$ cancel. This last verification is important at two,
where self-adjointness alone only forces twice this value to vanish.

Write $N$ in central and outer blocks as
$\left(\begin{smallmatrix}0&A\\ B&0\end{smallmatrix}\right)$.
The composite $AB$ vanishes by $M_j\adj(M_j)=0$ for each $j$.
To evaluate a composite one may use the indicated integral
representatives at the intermediate step because the maps descend
to the quotients. Hence $N^3=0$. Set
\[
                              T=\alpha I+N.
\]
We have $T=T^\dagger$ and $\omega(v,Tv)=0$. Both $T$ and
$T-I$ are invertible, since $\alpha$ and $\alpha-1$ are units in
each $R_n$ and a commuting nilpotent perturbation of a unit is a
unit. Explicitly, after dividing by the scalar part the inverse
of $I+L$ is $I-L+L^2$ when $L^3=0$.

\subsection{An obstruction in the centralizer}

\begin{lemma}\label{lem:central}
There is no additive endomorphism $B$ of $V$ with
\[
                  BT=TB,\qquad B+B^\dagger=I.
\]
\end{lemma}
\begin{proof}
Since $\alpha^3=1$, the binomial expansion gives
\[
     T^{64}=\alpha^{64}I+64\alpha^{63}N+
                    \binom{64}{2}\alpha^{62}N^2=\alpha I.
\]
Indeed the two nonscalar coefficients are divisible by $32$,
which kills $V$. Thus an additive $B$ commuting with $T$ also
commutes with $\alpha$ and is $R$-linear. Subtracting the scalar
part shows that it commutes with $N$.

A homomorphism from $R_{n_j}$ to $R_{n_k}$ sends the unit generator
to a multiple of $2^{\max(0,n_k-n_j)}$, since $2^{n_j}$ kills
that image. This applies entry by entry to $B_{kj}$ for the
outer blocks. In position $(0,j)$ of $BN=NB$ we get
\[
    2^{3-j} B_{00}M_j
       =\sum_{k=1}^3 2^{3-k}M_k B_{kj} \pmod{2^3}.
\]
For $k\ne j$ the valuation on the right is bounded below by
\[
       3-k+\max(0,n_k-n_j)
               =3-k+\max(0,2k-2j)=3-j+|k-j|.
\]
After dividing by $2^{3-j}$ the congruence is still valid modulo
$2^j$, and reducing it further modulo two leaves just
\[
            \overline{B}_{00}\overline M_j
                  =\overline M_j\overline{B}_{jj}
                   \quad\text{over }\F_4 .
\]
It follows that $\overline B_{00}$ preserves each of the two
coordinate lines and their diagonal. A matrix preserving the first
two is diagonal, and the third equates its two diagonal entries.
The central block of $B^\dagger$ is $\adj(B_{00})$ by the
orthogonal direct sum in \eqref{eq:traceform}. After reduction it
is the same scalar matrix. Their sum is zero modulo two, whereas
the central block of the identity remains the identity.
\end{proof}

The three outer lengths perform separate tasks. Distinct lengths
make the off-diagonal terms disappear at the chosen levels in all
three equations. The three lines then force the reduction of the
central block to be scalar. Using just two lines would allow a
diagonal matrix whose two entries have sum one. In particular
a simple parity argument applied to the total rank of $V$ would
miss the obstruction.

\section{Four parties determined by any pair}\label{sec:construction}

\subsection{Four pairings on one underlying group}

Give the four parties copies of the additive group $V$, with
pairings
\[
 \omega_i(v,w)=\omega(v,L_iw),\qquad
 (L_1,L_2,L_3,L_4)=(T-I,\ T-T^2,\ -T,\ I).
\]
The numbering $1,\ldots,4$ here refers to the external parties.
Each of their groups has all four internal summands from
Section~\ref{sec:module}. The operators $L_i$ are invertible
and self-adjoint. The pairings are alternating by the vanishing
of $\omega(v,Tv)$ and the identity
$\omega(v,T^2v)=\omega(Tv,Tv)=0$. Define
\begin{equation}\label{eq:M}
               M=\{(x,y,x+y,x+Ty):x,y\in V\}.
\end{equation}
Any two coordinates determine $x,y$ bijectively. For the third
and fourth coordinates one uses the difference $(T-I)y$. For
the first and fourth one uses $Ty$. All other cases use only
addition and subtraction.

To check isotropy in the sum of the four pairings, expand the
pairing of the words parametrized by $(x,y)$ and $(x',y')$.
The coefficient operators inside $\omega$ are
\[
\begin{array}{c|c}
  \text{arguments}&\text{coefficient}\\ \hline
  x,x'&L_1+L_3+I\\
  y,y'&L_2+L_3+T^2\\
  x,y'\ \text{and}\ y,x'&L_3+T .
\end{array}
\]
All vanish, so $M$ is isotropic. Its order is $|V|^2$, exactly
the square root of the ambient order. Hence $M=M^\perp$.

\subsection{Choosing the physical alphabets}

Write $V=Q\oplus P$ by grouping the first entries of all columns
in $Q$ and the second entries in $P$. Both are identified by
coordinates with $\bigoplus_j R_{n_j}$. Their common order is
\[
                  d=\prod_j 2^{2n_j}=2^{24}.
\]
The subgroup $P$ is preserved by $T$ because every $M_j$ kills
the second coordinate and every $\adj(M_j)$ has image in that
coordinate. Thus each $L_i$ preserves $P$. As $\omega$ vanishes
on $P$ and $|P|^2=|V|$, one has $P=P^{\perp_i}$ for every
$\omega_i$.

We require phase-space identifications which preserve the first
coordinate $q$ of $(q,p)$. For each $i$ put
\[
          \eta_i(p)(r)=\omega_i((0,p),(r,0)).
\]
This gives an isomorphism $P\to\widehat Q$, since its kernel is
orthogonal to all of $V$ and the group orders agree. Write
$\beta_i(q,r)=\omega_i((q,0),(r,0))$. Choose a homomorphism
$\theta_i:Q\to\widehat Q$ with
\begin{equation}\label{eq:upper}
           \theta_i(q)(r)-\theta_i(r)(q)=\beta_i(q,r).
\end{equation}
Indeed take an ordered decomposition of $Q$ into cyclic groups.
On the ordered generators put $\theta_i(e_j)(e_k)=\beta_i(e_j,e_k)$
for $j<k$ and zero for $j\ge k$. These values are killed by both
corresponding orders and hence extend bilinearly. Alternation
gives \eqref{eq:upper}. This construction requires no division
by two. The map
\[
                (q,p)\longmapsto (q,\eta_i(p)+\theta_i(q))
\]
now identifies $\omega_i$ with \eqref{eq:omega}. In particular
the shift of a word is read off directly from its $Q$-coordinate.

Let $X$ be any normalized common eigenvector of the Weyl operators
of $M$ under these four identifications. Let $Y$ be the code state
\begin{equation}\label{eq:Y}
          Y=|M|^{-1/2}\sum_{m\in M}
                       \ket{m_1,m_2,m_3,m_4}
\end{equation}
with each computational alphabet the underlying group $V$ itself.
Thus $X$ and $Y$ have local dimensions $d$ and $d^2$.
For $X$, no nonzero label can be supported on a pair, because the
complementary pair specifies the word. By \eqref{eq:projector}
every two-party reduction is maximally mixed. For $Y$ every
two-against-two flattening is a permutation matrix times
$|M|^{-1/2}$ by bijectivity on both pairs. It follows by further
tracing that all one-party reductions of both states are also
maximally mixed. Grouped powers preserve these properties.

\subsection{Why no power is a code state}

\begin{prop}\label{prop:nocode}
For every $m\ge1$, $X^m$ is inequivalent under local unitaries
to every finite abelian subgroup code state of the same format.
In particular $X^{2m}\not\sim_{\mathrm{LU}} Y^m$.
\end{prop}
\begin{proof}
The grouped labels are $M^{\oplus m}$, which have description
\eqref{eq:M} with $V$ replaced by $V^{\oplus m}$ and $T$ replaced
by $T^{\oplus m}$. The Weyl operators of a direct sum alphabet
are products of those on its factors. If the equivalence held,
the conclusion following \eqref{eq:half} would give additive
endomorphisms $F_i$ of $V^{\oplus m}$ preserving the joint subgroup
and satisfying
\[
        \omega_i^{\oplus m}(F_i u,v)
         +\omega_i^{\oplus m}(u,F_i v)=\omega_i^{\oplus m}(u,v).
\]
The third component of the image of a word would obey
\[
                    F_3(x+y)=F_1x+F_2y.
\]
Setting each variable to zero in turn gives $F_1=F_2=F_3$.
The fourth component yields
\[
           F_4(x+T^{\oplus m}y)=F_1x+T^{\oplus m}F_2y.
\]
Hence $F_4=F_1$ and $F_4$ commutes with $T^{\oplus m}$. Compress
$F_4$ to the first diagonal copy, giving $B:V\to V$. Since
$T^{\oplus m}$ acts diagonally, $BT=TB$. Evaluating the displayed
pairing identity for $i=4$ on vectors supported on that copy sees
only the diagonal block and gives $B+B^\dagger=I$. This violates
Lemma~\ref{lem:central}. Finally $Y^m$ is itself the code state
of $M^{\oplus m}$ in the direct sum of the alphabets.
\end{proof}

The diagonal compression need not preserve idempotence, even
though the transported translation projection is idempotent.
This accounts for the formulation of Lemma~\ref{lem:central}
in terms of additive endomorphisms alone.

\section{The returned state and the exact thresholds}\label{sec:fourproof}

\subsection{Removing conjugation}

Define an additive involution $J$ on $V$ with blocks
\[
             H,\quad H,\quad H,\quad -H,\qquad
                    H=\diag(1,-1)
\]
in the order $0,1,2,3$ of the internal summands. Each block
reverses its determinant pairing. In particular $J^\dagger=-J$.
The map commutes with $\alpha$ and with $N$. For the blocks from
the outer summands to the central one, the first columns of
$M_2,M_3$ are eigenvectors of $H$ with signs $+1,-1$,
respectively, and these are the signs on the incoming first
coordinates. For $M_1$ the difference of the first column and
its transform is divisible by two and the multiplier $2^2$
annihilates this difference modulo $2^3$. The reverse blocks
commute by taking adjoints, since opposite blocks of $N$ are
adjoint and the adjoint of each block of $J$ is its negative.
Thus $JT=TJ$.

As a result $J$ commutes with every $L_i$ and reverses every
$\omega_i$. Applying $J$ at all sites preserves the subgroup
\eqref{eq:M}. On the other hand complex conjugation of the
computational Weyl matrices sends $(q,\chi)$ to $(q,-\chi)$.
This also reverses the pairing and takes the labels of $X$ to
those of $\overline X$. Composing with $J$ at each site gives a
pairing-preserving label isomorphism from $X$ to $\overline X$.
Lemma~\ref{lem:lift} yields
\begin{equation}\label{eq:real}
                                 X\lu\overline X.
\end{equation}

\subsection{The conjugate-pair identity in coordinates}

We prove the identity of Diao \cite{d1,d2} directly on the label
groups in this example. Identify the local labels of the conjugate
copy with $V$ by conjugating the Weyl operators of the original
copy. In these coordinates its pairing is $-\omega_i$ and its
joint subgroup is $M$. The three registers of $X\pr X\pr\overline X$
therefore have local form $\omega_i\oplus\omega_i\oplus(-\omega_i)$.

In these three copies use new coordinates $u,v,w$ given by
\begin{equation}\label{eq:hyper}
            (u,v,w)\longmapsto(u+v,\ u+w,\ u+v+w).
\end{equation}
This integer change is invertible over any abelian group. For an
output $(a,b,c)$ its inverse is $u=a+b-c$, $v=c-b$, $w=c-a$.
Because the same change is used at all sites, the joint subgroup
is still $M\oplus M\oplus M$ in the new coordinates. Pairing two
triples gives
\[
   \omega_i(u,u')-\omega_i(v,w')-\omega_i(w,v').
\]
The first coordinate is the original phase space. The other two
have precisely the form \eqref{eq:omega} on the alphabet $V$,
with translation $v$ and character $-\omega_i(w,\cdot)$.
Under this character identification, the copy of $M$ in the
$w$-coordinates goes onto $M^\circ$ because $M=M^\perp$.
The $v$-coordinates give the translations by $M$. Thus the last
two coordinates form the label subgroup of $Y$.

Lemma~\ref{lem:lift} gives $X\pr X\pr\overline X\lu X\pr Y$.
Together with \eqref{eq:real} this proves $X^3\lu X\pr Y$.
Replacing three copies by this product repeatedly gives
\begin{equation}\label{eq:return}
                       X^{2m+1}\lu X\pr Y^m
                                \qquad(m\ge1).
\end{equation}
The same single auxiliary works for every $m$. The distinction
from Proposition~\ref{prop:nocode} is the additional copy on
both sides. The change \eqref{eq:hyper} mixes that copy with
the other two.

\subsection{A filter from the code back to the eigenstate}

Write $S:Q\to Q$ for the endomorphism induced by $T$ on $V/P$
using the fixed coordinates. The translation projection of $M$
is the subgroup
\[
             E=\{(u,v,u+v,u+Sv):u,v\in Q\}.
\]
The pure phases in $M$ annihilate $E$ by commutativity. Their
number is $|M|/|E|=d^2$, exactly the size of the annihilator in
$\widehat Q^{\,4}$. Hence they exhaust it. On any two positions
in the support of $X$ all these phase characters must agree,
as $X$ is their common eigenvector. The difference of the two
positions is in $E$ by the double annihilator identity. The
translations in $M$ act transitively on the resulting coset and
preserve the support, so it is the whole coset. After a product
shift we may write
\[
              X'=\sum_{u,v\in Q} f(u,v)
                         \ket{u,v,u+v,u+Sv}.
\]
The coefficients may have phases. We will use one local register
of $Y$ to prescribe all of them.

Use the coordinate identification $P=Q$. In the first party map
$\ket{q,p}$ to $\ket q$ if $p=q$, and to zero otherwise.
In the second party keep precisely $p=0$ and again output $\ket q$.
In the third and fourth parties apply respectively
\begin{align*}
      \ket{q,p}&\longmapsto |M|^{1/2}f(p,q-p)\ket q,\\
      \ket{q,p}&\longmapsto \ket q .
\end{align*}
The surviving words of \eqref{eq:Y} are indexed once each by
$x=(u,u)$ and $y=(v,0)$. The third register is $(u+v,u)$,
so its multiplier is $|M|^{1/2}f(u,v)$, cancelling the original
normalization and supplying exactly the wanted amplitude.
The first coordinate of the fourth register is $u+Sv$ since
$P$ is $T$-invariant. We obtain $X'$ and undo the shift. This
proves $Y\longrightarrow X$ without any condition on the choice
of the original eigenline.

\subsection{Exact and approximate conversion}

A nonzero tensor can be removed with nonzero amplitude by a
product covector. Choose any nonzero entry in a product basis
and take the corresponding coordinate covectors. Applying this
observation to \eqref{eq:return} gives
$X^{2b+1}\longrightarrow Y^b$ and allows the removal of any
additional copies. Conversely
\[
     Y^a\longrightarrow Y^{a-1}\pr X\lu X^{2a-1}.
\]
For $a=1$ the last equivalence is the identity. This proves
sufficiency of both thresholds, with exact output.

Suppose next that the local dimension of the source is strictly
smaller than that of the target. The ratio is at most $1/d$ in
both families of comparisons. The local support of a filtered
output has dimension at most that of the source. Let $\Pi$ be
its support projection at one party and let $Z$ be the unit target
of local dimension $D$. Since the marginal there is $I/D$,
\[
             \|(\Pi\otimes I)Z\|^2
                  =\frac{\operatorname{rank}\Pi}{D}\le\frac1d.
\]
Cauchy--Schwarz bounds the squared fidelity by the same number.

In matched dimensions, exact filtering between the two states
would use invertible maps since the target has full one-party
supports. For balanced unit vectors, general linear equivalence
implies local unitary equivalence. Indeed extract a scalar from
each invertible map to make its determinant one. The two resulting
vectors in one special linear orbit are critical, so Kempf--Ness
identifies them up to compact action. The original unit norms
then allow only a scalar phase. Proposition~\ref{prop:nocode}
rules out this equivalence.

For completeness we specify all hypotheses of the quantitative
result used to exclude approximate filtering. A nonempty set of
parties $J$ is a minimal support for a label subgroup $L$ if
$L[J]\ne0$ and every proper subset supports only zero.
Diao \cite[Corollary 9]{d2} proves the following bound for two
finite abelian Pauli stabilizer states in matching dimensions
on $k$ parties. Suppose the source label subgroup is generated
by its subgroups on minimal supports of size at least three,
the target has full one-party ranks and the states are locally
unitarily inequivalent. For every nonzero output of square local
filters the squared fidelity after normalization is at most
\[
                      1-\frac{1}{4\max\{k,5\}^{\,2}}.
\]
This is a result about arbitrary linear filters, including singular
ones. We use the bound only at $k=4$.

In $M$ the words with $x=0$ and those with $y=0$ in \eqref{eq:M}
generate the subgroup. Each of these two subgroups is on a triple,
and each triple is minimal since no pair supports any nonzero
word. The same is true for direct powers. The labels of $Y$ are
$M\oplus M^\circ$, and the direct sum of the local pairings
identifies $M^\circ$ with $M$ by maps preserving the party
supports. Thus powers of $Y$ satisfy the same generation
condition. Either state can serve as the source in the estimate.
The target ranks and the inequivalence were established above.

\begin{proof}[Conclusion of Theorem~\ref{th:four}]
For $X^a\longrightarrow Y^b$, smaller dimension means $a<2b$.
At $a=2b$ the quantitative estimate gives at most $99/100$.
All $a\ge2b+1$ give exact conversions. For
$Y^a\longrightarrow X^b$ the smaller dimension case is $2a<b$,
and equality $2a=b$ again gives at most $99/100$. All $2a\ge b+1$
give exact conversions. Equation~\eqref{eq:return} and
Proposition~\ref{prop:nocode} give the two claimed equivalence
statements.
\end{proof}

\section{Consequences and scope}\label{sec:consequences}

\subsection{Spectral equalities and vanishing tests}

For a unit tensor, the squared singular values of a flattening
are the eigenvalues of the reduction to one side of the cut.
For $X^{2m}$ and $Y^m$ all nontrivial cuts have smaller side of
size one or two parties. Writing $D=d^{2m}$ for the common local
dimension, a cut with smaller side of size $j$ has $D^j$ nonzero
singular values, all equal to $D^{-j/2}$. The two states therefore
agree on every flattening spectrum, with multiplicities.

An ordinary spectral point in the sense of Strassen
\cite{strassen,cvz} is a normalized, additive and multiplicative
nonnegative function of tensors monotone for restriction by local
linear maps. Writing it as $F$, one has $F(Z)\ge1$ on nonzero
tensors since some product covector contracts $Z$ to the scalar
unit after rescaling. Equation~\eqref{eq:return} gives
\[
               F(X)^{2m} F(X)=F(Y)^m F(X).
\]
Cancellation of the positive real number $F(X)$ proves equality
of the two spectral values. Meanwhile neither state can degenerate
to the other, since a sequence of filtered outputs approaching a
unit vector would have squared fidelities tending to one. The
exact thresholds imply that even if the number of common powers
varies, the fidelity bound stays uniform at matching dimensions.

The example also explains a feature of the proof of
Theorem~\ref{th:psd}. By Lemma~\ref{lem:test} some vector
permutation test $f$ distinguishes $X^2$ and $Y$. For every
such test the identity $X^3\lu X\pr Y$ implies
\[
                   (f(X)^2-f(Y))f(X)=0.
\]
Consequently $f(X)=0$ and $f(Y)\ne0$. This produces vanishing
permutation contractions without a search over permutations.
Tracing out the fourth party turns this example into failure of
cancellation for three-party positive semidefinite matrices. To
verify the latter claim, put
\[
      R=\tr_4\ket{X^2}\bra{X^2},\qquad
      S=\tr_4\ket{Y}\bra{Y},\qquad D'=\tr_4\ket X\bra X .
\]
Equation~\eqref{eq:return} at $m=1$ gives $R\pr D'\lu S\pr D'$.
If $R\lu S$, purification in the fourth space, exactly as in
Section~\ref{sec:tests}, would give $X^2\lu Y$. Thus the number
of matrix factors in Theorem~\ref{th:psd} is sharp as well.

\subsection{Varying the central length}

The local dimension $2^{24}$ is an explicit example. The same
argument gives an infinite family while keeping the three outer
summands fixed.

\begin{prop}\label{prop:family}
For every integer $h\ge3$ the conclusions of
Theorem~\ref{th:four} hold with $d=2^{2(h+9)}$.
\end{prop}
\begin{proof}
Replace $n_0=3$ by $h$ and $N_{0j}$ by $2^{h-j}M_j$, retaining
$n_j=2j-1$ and $N_{j0}$ for the outer summands. Both directions
still have denominator $2^j$ in the pairing. The identity $N^3=0$
is unchanged. If $e=\max(h,5)$, take $r=2^{2(e+1)}$. Then
$r\equiv1\pmod3$, and both $r$ and $\binom r2$ are divisible by
$2^e$. Hence $T^r=\alpha I$, so the centralizer is again
$R$-linear. In the centralizer congruences modulo $2^h$ the
valuation bound becomes $h-j+|k-j|$. After division by $2^{h-j}$
it separates the same three lines modulo two. This gives exactly
the obstruction of Lemma~\ref{lem:central}.

The block for $M_1$ in the commutation test for $J$ now has
multiplier $2^{h-1}$, so the discrepancy divisible by two still
vanishes. The remaining two blocks intertwine the signs integrally.
The alphabets have order $2^{2(h+1+3+5)}$ and $P$ remains invariant.
The definitions of the four pairings and $M$, the coordinate change
\eqref{eq:hyper}, the filter, and the minimal support argument use
only these verified properties. This proves all assertions.
\end{proof}

\subsection{What compactness does and does not give}

For a fixed pair of inequivalent three-party unit states $A,B$
and fixed upper bounds on the three auxiliary dimensions, there
is a positive distance from exact local unitary equivalence even
when the auxiliary is allowed to vary. Indeed for each allowed
format the function
\[
       (C,U_1,U_2,U_3)\longmapsto
       \left\|(\bigotimes_i U_i)(A\pr C)-B\pr C\right\|
\]
is continuous on the unit sphere times a compact group. Its
minimum is positive by Theorem~\ref{th:main}, and there are only
finitely many formats. This argument gives no uniform lower
bound as the auxiliary dimensions grow. It also does not extend
by compactness to normalized outputs of filters with success
probability tending to zero. In the four-party construction the
quantitative input of \cite{d2} handles precisely this latter
issue for the comparisons without an auxiliary.

The two boundary statements leave different structural questions.
At three parties the proof identifies closed representatives for
semistable endpoints. If neither endpoint is polystable, two orbit
closures can have the same closed orbit without an inclusion
between them. At four parties the explicit example exhibits a
failure with maximal two-party mixing. Propositions~\ref{prop:tuple}
and~\ref{prop:min} restrict the form of any smaller auxiliary for
such a failure. Determining the minimum possible local dimensions
would require additional information beyond the obstruction used
here.


\begin{thebibliography}{99}
\small
\bibitem{bfg}
S.~Bravyi, D.~Fattal and D.~Gottesman,
\emph{GHZ extraction yield for multipartite stabilizer states},
\arxiv{quant-ph/0504208}.

\bibitem{scaling}
P.~B\"urgisser, A.~Garg, R.~Oliveira, M.~Walter and A.~Wigderson,
\emph{Alternating minimization, scaling algorithms, and the null-cone
problem from invariant theory}, \arxiv{1711.08039}.

\bibitem{schwarz}
M.-D.~Choi,
\emph{A Schwarz inequality for positive linear maps on
$C^*$-algebras}, Illinois J. Math. \textbf{18} (1974), 565--574.

\bibitem{choi}
M.-D.~Choi, \emph{Completely positive linear maps on complex matrices},
\href{https://doi.org/10.1016/0024-3795(75)90075-0}{Linear Algebra Appl.
\textbf{10} (1975), 285--290}.

\bibitem{cvz}
M.~Christandl, P.~Vrana and J.~Zuiddam,
\emph{Universal points in the asymptotic spectrum of tensors},
\arxiv{1709.07851}.

\bibitem{d1}
Z.~Diao, \emph{The tensor spectrum of stabilizer states and the
failure of cancellation}, \hex{2612.01744v1}.

\bibitem{d4}
Z.~Diao, \emph{Four-party stabilizer states: unique factorization
and a filtering gap}, \hex{2612.03826v1}.

\bibitem{d2}
Z.~Diao, \emph{Equal tensor spectra and a uniform local filtering
gap}, \hex{2612.10865v2}, especially Theorems 5 and 8, Corollary 9
and Proposition 10.

\bibitem{kempf}
G.~R.~Kempf, \emph{Instability in invariant theory},
\href{https://annals.math.princeton.edu/1978/108-2/p04}{Ann. of Math.
(2) \textbf{108} (1978), 299--316}.

\bibitem{kn}
G.~Kempf and L.~Ness, \emph{The length of vectors in representation
spaces}, in \emph{Algebraic Geometry}, Lecture Notes in Math.
\href{https://doi.org/10.1007/BFb0066647}{\textbf{732}, Springer,
1979, pp.~233--243}.

\bibitem{kraus}
B.~Kraus, \emph{Local unitary equivalence of multipartite pure states},
\href{https://doi.org/10.1103/PhysRevLett.104.020504}{Phys. Rev. Lett.
\textbf{104} (2010), 020504}.

\bibitem{git}
D.~Mumford, J.~Fogarty and F.~Kirwan,
\emph{Geometric Invariant Theory}, 3rd ed.,
\href{https://link.springer.com/book/9783540569633}{Springer, 1994}.

\bibitem{neven}
A.~Neven, D.~Gunn, M.~Hebenstreit and B.~Kraus,
\emph{Local transformations of multiple multipartite states},
\arxiv{2007.06256}.

\bibitem{rains}
E.~M.~Rains, \emph{Polynomial invariants of quantum codes},
\arxiv{quant-ph/9704042}.

\bibitem{strassen}
V.~Strassen, \emph{The asymptotic spectrum of tensors},
J. Reine Angew. Math. \textbf{384} (1988), 102--152.

\bibitem{tm}
J.~Turner and J.~Morton, \emph{A complete set of invariants for
LU-equivalence of density operators}, \arxiv{1507.03350}.

\bibitem{vdn}
M.~Van den Nest, J.~Dehaene and B.~De Moor,
\emph{Local invariants of stabilizer codes}, \arxiv{quant-ph/0404106}.

\bibitem{vrana}
P.~Vrana, \emph{On the algebra of local unitary invariants of pure
and mixed quantum states}, \arxiv{1101.2514}.
\end{thebibliography}
\end{document}